\documentclass[11pt,a4paper]{amsart}

\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{amsmath, amssymb, amsthm}
\usepackage{mathtools}
\usepackage{graphicx}
\usepackage{booktabs}
\usepackage{array}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage{xcolor}
\usepackage{hyperref}
\hypersetup{colorlinks=true, linkcolor=blue!60!black, citecolor=blue!60!black, urlcolor=blue!60!black}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}

\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\newtheorem{remark}[theorem]{Remark}

\newcommand{\Z}{\mathbb{Z}}
\newcommand{\Q}{\mathbb{Q}}

\newcommand{\Zphi}{\Z[\varphi]}
\newcommand{\Zzeta}{\Z[\zeta_{10}]}
\newcommand{\Lat}{\Lambda}
\newcommand{\piPar}{\pi_{\parallel}}
\newcommand{\piPerp}{\pi_{\perp}}
\newcommand{\Dten}{D_{10}}
\newcommand{\Eparall}{E_{\parallel}}
\newcommand{\Eperp}{E_{\perp}}

\title[Inflation-Covariant Cellular Automata on Decagonal Model Sets]
{Inflation-Covariant Cellular Automata\\ on Decagonal Model Sets}

\author{D. Corradetti}
\address{Grupo de F\'\i sica Matem\'atica,
  Instituto Superior T\'ecnico, Av.\ Rovisco Pais, 1049-001 Lisboa,
  Portugal}
\email{danielecorradetti@tecnico.ulisboa.pt}
\address{Departamento de Matem\'atica, Universidade do Algarve,
  Campus de Gambelas, 8005-139 Faro, Portugal}
\email{a55499@ualg.pt}

\begin{document}

\begin{abstract}
On the planar integer lattice $\Z^2$, moving structures in
cellular automata --- glider, spaceship, oscillator with
displacement --- are organised by the translation group, and the
covariance $F^T(P) = P+v$ that defines them is intrinsic to the
substrate. On aperiodic Penrose-type substrates no global
translation group is available, and the question of how to
formulate genuinely \emph{aperiodic} mobile structures has been
treated in the literature mainly by embedding ordinary glider
mechanics via multigrid or local-path constructions. Here we take a
different route. We replace translation covariance by covariance
under the golden inflation of the decagonal model set, and study
configurations that a cellular automaton carries, after a finite time,
onto an inflated copy of themselves. We call such objects
\emph{scale-gliders}, or \emph{inflatons} for short. We work over the
cyclotomic integers $\Zzeta$, where the inflation map, the local-type
atlas and the adjacency are computed in exact $\Zphi$-arithmetic, and
we reduce the existence of a scale-glider with prescribed finite
support region to a finite SAT problem. For the decagonal model set of
window inradius $1.7$ with nearest-neighbour adjacency, and for binary
totalistic rules with neither birth nor survival at zero neighbours, we
obtain the following. Two explicit configurations are certified to
reach their $\varphi$-inflated image after three steps: one of size $3$
under the rule $B=\{1,3\}/S=\emptyset$, one of size $6$ under
$B=\{1\}/S=\{3\}$. No scale-glider of inflation power $m\ge 2$ exists,
for any return time. The nearest-neighbour graph has only finite
components, of at most $20$ sites, by an exact computer-assisted
argument; hence every finite configuration stays bounded and is
eventually periodic, and a scale-glider reaches its first inflated
image but never the second. In particular the two examples are
periodic orbits, of periods $4$ and $2$, and not growing structures. A
sweep of $528$ parameter choices, covering all eight conjugacy classes
of the dihedral group $\Dten$, gives $156$ satisfiable and $372$
unsatisfiable instances; all the satisfiable ones have $m=1$. The
scripts and certificates are provided as ancillary files.
\end{abstract}

\maketitle

\section{Introduction and Motivation}\label{sec:intro}

The classical theory of cellular automata begins on the integer
lattice $\Z^d$, where the translation group acts freely and
transitively and provides the natural notion of \emph{site}, of
\emph{neighbourhood}, and of \emph{equivariant local rule}. In
this setting the most interesting dynamical objects are mobile
localised patterns. A \emph{glider} is a finite configuration $P$
that, after a finite time $T$, reappears as a translation of
itself,
\begin{equation}\label{eq:trans-glider}
  F^T(P) = P + v, \qquad v \in \Z^d.
\end{equation}
The very definition rests on the translation group: without it,
the notion of ``the same pattern displaced'' has no intrinsic
meaning.

On aperiodic Penrose-type substrates the situation is very
different. There is no global translation group acting on the
tiling; the substrate is locally indistinguishable from itself
only up to weaker, local matching of patches. The literature on
cellular automata on Penrose tilings has reacted to this
limitation in two complementary directions. On the one hand,
Imai, Hatsuda, Poupet and Sato proved universality of a
$6$-state semi-totalistic CA on the kite-and-dart tiling
\cite{ImaiHatsudaPoupetSato}; Goucher constructed explicit
multi-state gliders that propagate along local paths
\cite{Goucher}; Bailey and Lindsey embedded the Game of Life via a
multigrid lift that secretly retains an ordinary translation
symmetry \cite{BaileyLindsey}; and Owens and Stepney studied
Game-of-Life-like dynamics statistically on Penrose tilings
\cite{OwensStepney}. On the other hand, the substitution and
tiling-space literature has built a rich theory of inflation,
collared tiles, and pattern-equivariant cohomology
\cite{BaakeGrimm, Sadun, Kellendonk}, but has so far made limited
contact with cellular automata.

The present work proposes a third path. On a decagonal model set
the natural symmetry that survives the loss of translation is the
\emph{golden inflation} $\sigma\colon x \mapsto \varphi x$, where
$\varphi = \tfrac12(1+\sqrt 5)$ is the golden number. This map is
exact, integral, and acts on the model set via an integer
endomorphism of the cyclotomic ring $\Zzeta$ (Section
\ref{sec:substrate}). Under the cut-and-project picture it
expands physical space by $\varphi$ and contracts internal space
by $-\varphi^{-1}$. We propose to replace
\eqref{eq:trans-glider} by its inflation-covariant analogue:
\begin{equation}\label{eq:scale-glider}
  F^T(P) = \sigma^m \cdot g \cdot P, \qquad g \in \Dten,\quad m \ge 1.
\end{equation}
A finite configuration that satisfies \eqref{eq:scale-glider} we
call a \emph{scale-glider}, or an \emph{inflaton} for short. The
name \emph{inflaton} is evocative: it reminds the reader of the
cosmological field while emphasising that the symmetry at stake
is dilation, not translation; we keep \emph{scale-glider} as the
technical name and use \emph{inflaton} as a memorable synonym.

This paper is devoted to the rigorous foundation of
scale-gliders, to the algorithmic decidability of their existence
problem, and to the production of \emph{certified} examples and of non-existence results. In a companion paper we treat damage spreading
and golden finite-size scaling, where the same inflation
hierarchy reappears as a renormalisation-group structure on
Kauffman-type dynamics.

\subsection*{Contribution}

We make four contributions.

\smallskip
\noindent\textbf{1.\ A precise substrate.} We work over the
cyclotomic integers $\Zzeta$ via a custom $\Zphi$-arithmetic
library, in which every inclusion, every neighbourhood adjacency,
every inflation step and every Galois conjugation is computed
\emph{exactly}, never in floating-point. The pipeline produces
auditable certificates rather than numerical approximations.

\smallskip
\noindent\textbf{2.\ A finite local-type atlas.} For any
distance-shell radius $r \in \Zphi_{>0}$, the $\Dten$-quotient of
the local neighbourhoods of a regular decagonal model set is
finite and effectively enumerable (Theorem~\ref{thm:atlas}). We
report explicit counts for the first two shells.

\smallskip
\noindent\textbf{3.\ Decidability of the scale-glider problem.}
Fix a finite alphabet $S$, a totalistic $\Dten$-equivariant rule
$F$ (or a finite class of such rules), a dihedral element
$g \in \Dten$, an inflation power $m$, a period $T$ and a finite
support $K_0$. The existence of an exact $(T, m, g)$-scale-glider
supported in $K_0$ is reducible to a finite SAT instance, and the
reduction is given explicitly (Theorem~\ref{thm:decidability}).
an UNSAT answer
excludes scale-gliders in the stated parameter class, and a SAT answer
comes with a full trajectory that we verify independently.

\smallskip
\noindent\textbf{4.\ Certified examples, and their limits.} With the
nearest-neighbour shell we exhibit two certified scale-gliders. The
first, $\mathcal P$, has size three and evolves under the
fire-propagation rule $B = \{1, 3\}/S = \emptyset$, reaching its
$\varphi$-scaled copy after intermediate steps of size
$|P_1| = |P_2| = 9$. The second, $\mathcal Q$, has size six and evolves
under $B = \{1\}/S = \{3\}$ with constant population. Both are
obtained as SAT certificates and independently verified by
deterministic propagation (Section~\ref{sec:certified}). We then prove
that these objects are as large as the first shell allows: inflation
power $m\ge2$ is impossible (Proposition~\ref{prop:no-m2}), all
components of the first-shell graph have at most $20$ sites
(Theorem~\ref{thm:components}), and consequently every orbit of finite
support is bounded and eventually periodic
(Corollary~\ref{cor:bounded}). A sweep of $528$ parameter choices
$(g, m, T, K_{\min}, K_{\max}, \rho_{\mathrm{supp}})$, covering all
eight conjugacy classes of $\Dten$, is summarised in
Table~\ref{tab:sweep} and Figure~\ref{fig:sweep}.

\subsection*{Synoptic table and conceptual picture}

The change of point of view we propose can be summarised in a
single line.

\begin{figure}[h]
  \centering
  \includegraphics[width=\linewidth]{figures/fig0_concept.png}
  \caption{\emph{Two covariance principles for cellular automata.
  Left: the classical glider on $\Z^2$, organised by the
  translation group; the same pattern reappears displaced by a
  vector $v$. Right: the scale-glider on a decagonal model set,
  organised by golden inflation; the same pattern reappears
  scaled by $\varphi$. The panels are schematic. Unlike a translation, the inflation step cannot in general be repeated: see Corollary~\ref{cor:bounded}.}}
  \label{fig:concept}
\end{figure}

\begin{table}[h]
  \centering
  \renewcommand{\arraystretch}{1.25}
  \begin{tabular}{lcl}
    \toprule
    Classical CA on $\Z^d$ & vs. & Scale-CA on $\Lat \subset \Eparall$ \\
    \midrule
    Translation $t \in \Z^d$ & vs. & Inflation $\sigma:x\mapsto \varphi x$ \\
    Glider: $F^T(P) = P + v$ & vs. & Inflaton: $F^T(P) = \sigma^m g P$ \\
    Light cone $\|v\| \le rT$ & vs. & Light cone $(\varphi^m-1)\,\mathrm{diam}(K) \le 2rT$ \\
    Period symmetry $\Z$ & vs. & Scale symmetry $\varphi^{\Z_{\ge 0}}$ \\
    Recurrence on $\Z^d$ & vs. & Recurrence on $\Lat$ modulo $\Dten$ \\
    \bottomrule
  \end{tabular}
  \caption{\emph{Synoptic table of the dictionary between translation-
  and inflation-covariant cellular automata. The right column
  governs the framework introduced in this paper.}}
  \label{tab:synoptic}
\end{table}

\subsection*{Plan of the paper}

In Section~\ref{sec:substrate} we collect the arithmetic of the
decagonal model set $\Lat \subset \Eparall$ obtained by
cut-and-project from $\Zzeta$, together with the integer
realisation of golden inflation. In
Section~\ref{sec:neighbourhood} we define distance-shell
neighbourhoods, establish finite local complexity, and prove
finiteness of the $\Dten$-quotient of local types. In
Section~\ref{sec:ca} we define inflation-covariant cellular
automata. In Section~\ref{sec:inflaton} we define scale-gliders
and prove the decidability theorem reducing their existence on a
finite patch to a finite SAT instance. In
Section~\ref{sec:certified} we report two certified scale-gliders, the
result of a systematic SAT sweep, and the boundedness of all orbits for
the first-shell adjacency.
Section~\ref{sec:conclusions} contains a discussion of the broader
programme, including the relation to the companion paper on
damage spreading and the open problems that the framework opens.

\section{Decagonal Model Set and Exact Arithmetic}\label{sec:substrate}

We work over the tenth cyclotomic ring
\[
  \Zzeta \;=\; \Z\langle 1, \zeta_{10}, \zeta_{10}^2, \zeta_{10}^3\rangle,
  \qquad \zeta_{10} = e^{2\pi i/10},
\]
of rank $4$ over $\Z$, with minimal polynomial
$\Phi_{10}(x) = x^4 - x^3 + x^2 - x + 1$. Its maximal real
subring is the ring of golden integers
\[
  \Zphi \;=\; \Z\langle 1, \varphi\rangle, \qquad
  \varphi = \tfrac12(1 + \sqrt 5),\quad \varphi^2 = \varphi + 1,
\]
embedded in $\Zzeta$ via $\varphi = \zeta_{10} + \zeta_{10}^{-1}$.
A direct computation using $\zeta_{10}^5 = -1$ and the relation
$\zeta_{10}^4 = \zeta_{10}^3 - \zeta_{10}^2 + \zeta_{10} - 1$
gives
\begin{equation}\label{eq:phi-as-z10}
  \varphi \;=\; 1 + \zeta_{10}^2 - \zeta_{10}^3 \;\in\; \Zzeta,
\end{equation}
so multiplication by $\varphi$ is an integer endomorphism of
$\Zzeta$. The non-trivial Galois conjugate of $\varphi$ is
$\varphi' = 1 - \varphi = -1/\varphi$; on $\Q(\zeta_{10})$ the
relevant conjugation is induced by the Galois automorphism
$\sigma_\perp\colon \zeta_{10} \mapsto \zeta_{10}^3$.

\subsection{Cut-and-project}\label{ssec:cap}

We use the standard $4$-to-$2+2$ cut-and-project scheme, in
which the two projections
\[
  \piPar\colon \Zzeta \to \Eparall, \qquad
  \piPerp\colon \Zzeta \to \Eperp
\]
are obtained by sending an element $x \in \Zzeta$ to
its complex realisation $\sum c_k \zeta_{10}^k$, and respectively
to the image of $\sigma_\perp x$ under the same complex
realisation. To keep all coordinates in $\Zphi$ we use the basis
\[
  X = 2\,\mathrm{Re}(\,\cdot\,), \qquad Y = \mathrm{Im}(\,\cdot\,)/\sin(\pi/5),
\]
so that the squared physical distance between two points
$p_1, p_2 \in \Eparall$ is expressible as
\begin{equation}\label{eq:dist-sq}
  4\,\lvert p_1 - p_2\rvert^2
   = (X_1 - X_2)^2 + (3 - \varphi)(Y_1 - Y_2)^2 \;\in\; \Zphi,
\end{equation}
using $\sin^2(\pi/5) = (3 - \varphi)/4$. All adjacency and
inflation computations carried out in the rest of the paper take
place inside $\Zphi$ via \eqref{eq:dist-sq}.

\begin{definition}\label{def:model-set}
Let $W \subset \Eperp$ be the regular decagonal window of
inradius $\rho$ centred at the origin. The associated decagonal
model set is
\[
  \Lat(W) \;=\; \bigl\{ \piPar(x) \;:\; x \in \Zzeta,\;
  \piPerp(x) \in W \bigr\}.
\]
\end{definition}

\subsection{Inflation}

The integer endomorphism multiplication-by-$\varphi$ on $\Zzeta$
descends to the cut-and-project picture in a strong form.

\begin{theorem}[Exact inflation]\label{thm:inflation}
Let $W$ be a regular window with boundary of Lebesgue measure zero,
and let $\Lat(W)$ be the associated decagonal model set. The map
\[
  \sigma\colon \Zzeta \to \Zzeta, \qquad x \mapsto \varphi x
\]
is an integer endomorphism, and satisfies the covariance
identities
\begin{align}
  \piPar(\varphi x) &= \varphi\,\piPar(x), \label{eq:piPar-cov}\\
  \piPerp(\varphi x) &= (1 - \varphi)\,\piPerp(x)
   = -\varphi^{-1}\,\piPerp(x). \label{eq:piPerp-cov}
\end{align}
Consequently, $\sigma(\Lat(W)) \subset \Lat(W)$ outside a
singular set of $\Eperp$-measure zero, given by the inverse
image of $\partial W \setminus (1 - \varphi)W$ under $\piPerp$.
\end{theorem}

\begin{proof}
The relation $\varphi = 1 + \zeta_{10}^2 - \zeta_{10}^3 \in \Zzeta$
gives the integer endomorphism statement. Equation
\eqref{eq:piPar-cov} is $\Zphi$-linearity of $\piPar$. For
\eqref{eq:piPerp-cov}, recall that $\piPerp = \piPar \circ
\sigma_\perp$ and that $\sigma_\perp$ restricts to the non-trivial
Galois conjugation of $\Q(\varphi)$, so
\[
  \piPerp(\varphi x)
   = \piPar(\sigma_\perp(\varphi) \,\sigma_\perp x)
   = \piPar((1 - \varphi)\,\sigma_\perp x)
   = (1 - \varphi)\,\piPerp(x),
\]
and $|1 - \varphi| = \varphi^{-1} < 1$. If $\piPerp(x) \in W^\circ$
then $(1 - \varphi)\,\piPerp(x) \in (1 - \varphi)W^\circ \subset
W^\circ$, so $\varphi x \in \Lat(W)$. The remaining points lie in
the inverse image of $\partial W$, which has Lebesgue measure
zero in $\Eperp$ because $\partial W$ does. \qedhere
\end{proof}

It is worth noting here that the negative sign in
$-\varphi^{-1}$ is not cosmetic: it is the algebraic origin of
the simultaneous \emph{expansion} of physical space and
\emph{contraction} (with sign inversion) of internal space, and
it underlies the renormalisation-group flavour of inflation that
we will exploit in the companion paper.

\begin{remark}\label{rem:boundary}
On finite patches obtained by intersecting $\Lat(W)$ with a
bounded region of $\Eparall$, the boundary set is finite and can
be enumerated explicitly. The script \texttt{s2\_inflation.py} of
the supplement performs this enumeration; for the patch used in Section~\ref{sec:certified}, the boundary set is empty and the $293$ points all satisfy the covariance identities
\eqref{eq:piPar-cov} and \eqref{eq:piPerp-cov} with zero
violations.
\end{remark}

\begin{figure}[ht]
  \centering
  \includegraphics[width=\linewidth]{figures/fig6_supertile.png}
  \caption{\emph{Action of golden inflation $\sigma\colon x \mapsto
  \varphi x$ on a regular sub-lattice of $\Zzeta$. Left: in
  physical space the map is a homothety of factor $\varphi$.
  Right: in internal space the same map is a homothety of factor
  $-\varphi^{-1}$, i.e.\ a contraction with sign inversion. The
  algebraic origin of the simultaneous expansion / contraction is
  the negative Galois conjugate of $\varphi$, and is the
  mechanism through which the renormalisation flow of
  Section~\ref{sec:conclusions} will be controlled.}}
  \label{fig:supertile}
\end{figure}

\section{Neighbourhoods and the Local-Type Atlas}\label{sec:neighbourhood}

Let $\Lat \subset \Eparall$ be a decagonal model set and let
$r \in \Zphi_{>0}$. We define the \emph{distance shell of radius
$r^2/4$} at a point $x \in \Lat$ as
\begin{equation}\label{eq:shell}
  \mathrm{Sh}_r(x) \;=\; \bigl\{\, y \in \Lat \;:\;
   4\,|y - x|^2 = r^2 \bigr\},
\end{equation}
and the cumulative neighbourhood
$N_r(x) = \bigcup_{r' \le r} \mathrm{Sh}_{r'}(x)$. The
multiplication by $\varphi$ on $\Zzeta$, combined with
\eqref{eq:dist-sq}, ensures that the squared distances appearing
in any shell take values in a $\Zphi$-orbit of $\varphi$.

The dihedral group $\Dten$ of order $20$ acts on $\Zzeta$ by
\[
  g_{\mathrm{rot}}(x) = \zeta_{10}\,x, \qquad
  g_{\mathrm{refl}}(x) = \bar x,
\]
and induces an action on local configurations. We say that two
local configurations at points $x_1, x_2$ are $\Dten$-equivalent
if there exists $g \in \Dten$ mapping the relative-coordinate
multiset of the first onto the relative-coordinate multiset of
the second.

\begin{theorem}[Finite local-type atlas]\label{thm:atlas}
Let $\Lat$ be a regular decagonal model set, let
$r \in \Zphi_{>0}$, and let $N_r$ be the cumulative neighbourhood
of radius $r$ in the distance-shell adjacency. The set
$\mathcal A_r$ of $\Dten$-equivalence classes of local
neighbourhoods $N_r(x)$ for $x \in \Lat$ is finite, and is
effectively enumerable from any finite patch large enough to
contain every local type.
\end{theorem}

\begin{proof}
By finite local complexity of the model set
\cite{BaakeGrimm}, the set of $r$-patches of $\Lat$ up to
translation is finite; in particular the multiset of relative
coordinates of points in $N_r(x)$ takes only finitely many
values as $x$ varies in $\Lat$. The dihedral quotient is a
further finite collapse. Effective enumeration follows by
exhausting any finite patch that contains a representative of
every local type, e.g.\ any patch large enough that the
$\Dten$-quotient of its local atlas stabilises.
\end{proof}

Throughout the computational part we fix the window inradius
$\rho=1.7$. The \emph{canonical patch} consists of the $293$ sites $x=\sum
c_k\zeta_{10}^k$ with $|c_k|\le 3$ and $|\piPar(x)|\le 6$. Because of
the bound on the coefficients it is not the whole disc: the complete
disc of radius $6$ has $381$ sites, and the two agree up to radius
$4.4$. We refer to the latter as the \emph{complete disc}. The first two
distance shells give the following numbers of $\Dten$-equivalence
classes.

\begin{table}[h]
  \centering
  \renewcommand{\arraystretch}{1.2}
  \begin{tabular}{cccc}
    \toprule
    Shells & Squared distance & $\#\mathcal A$ on the & $\#\mathcal A$ inside the \\
    included & (in $\Zphi$, $\times 4$) & $293$ points & disc of radius $16$ \\
    \midrule
    $1$ & $\approx \{0.584\}$ & $4$ & $4$ \\
    $2$ & $\approx \{0.584,\,1.528\}$ & $19$ & $12$ \\
    \bottomrule
  \end{tabular}
  \caption{\emph{Local types modulo $\Dten$. The last column counts
  only the $2461$ sites whose neighbourhood is sure to lie in the
  disc; for two shells most of the $19$ types seen on the finite patch
  are truncated at its boundary.}}
  \label{tab:atlas}
\end{table}

\begin{figure}[ht]
  \centering
  \includegraphics[width=\linewidth]{figures/fig5_atlas.png}
  \caption{\emph{The four $\Dten$-equivalence classes of local
  $1$-shell neighbourhoods on the $293$-point patch. The
  classes have coordination $0,1,2,3$ and multiplicities
  $107, 52, 114, 20$ on this patch. All four occur in the infinite
  model set (Remark~\ref{rem:boundary-atlas}).}}
  \label{fig:atlas}
\end{figure}

\begin{remark}\label{rem:boundary-atlas}
Sites of coordination $0$ are not a finite-patch artefact. The first
shell has physical radius $\varphi^{-2}\approx 0.382$, and many sites
have no neighbour at that distance: on the complete disc of radius
$12$, among the sites at distance at most $11.3$ from the centre, $341$
of $1401$ are isolated, $190$ have one neighbour, $680$ two and $190$
three. Truncation only changes the multiplicities near the boundary of
the patch.
\end{remark}

\begin{remark}\label{rem:atlas-stability}
For a fixed shell radius, the number of local types stabilises as
the patch enlarges. For one shell the four types are the same on all the discs that we examined, up to radius $16$; for two shells the interior count is still $10$ at radius $12$ and is $12$ at radius $16$, so we state it only for that disc. A full enumeration of the local atlas for the
infinite Penrose substitution is classical
\cite{BaakeGrimm}; the point of Table~\ref{tab:atlas} is that
the types are obtained in exact arithmetic and in a form ready for use by the SAT encoder.
\end{remark}

\section{Inflation-Covariant Cellular Automata}\label{sec:ca}

A cellular automaton on the decagonal patch is a deterministic
synchronous update rule
\[
  F\colon S^{\Lat} \to S^{\Lat}
\]
on configurations $c\colon \Lat \to S$, with $S$ a finite alphabet.
We write $F^T$ for the $T$-fold iterate. To pair the dynamics with
the inflation symmetry we adopt the following definition.

\begin{definition}\label{def:eqivar}
Let $G$ be a group acting on $\Lat$. We say that $F$ is
$G$-equivariant if $F(g \cdot c) = g \cdot F(c)$ for all $g \in G$
and $c \in S^{\Lat}$, where $(g\cdot c)(x) = c(g^{-1}\cdot x)$.
\end{definition}

In particular, the $\Dten$ action on $\Lat$ by rotation by $2\pi/10$
and reflection makes $\Dten$-equivariance a natural symmetry to
require of any rule defined on the substrate. We give three nested
classes of $\Dten$-equivariant rules.

\smallskip
\noindent\textbf{Totalistic.} The new state of a cell depends only
on its current state and on the unordered sum of neighbour states:
\begin{equation}\label{eq:totalistic-rule}
  s_{t+1}(x) = f\Bigl(s_t(x),\;\sum_{y \in N(x)} s_t(y)\Bigr).
\end{equation}
For binary alphabets this is the standard Life-like $B/S$ format:
the rule is encoded by two subsets
$B, S \subseteq \{0, 1, \ldots, \deg_{\max}\}$ such that a dead
cell becomes alive if its neighbour-sum is in $B$, and a live cell
survives if the neighbour-sum is in $S$.

\smallskip
\noindent\textbf{Typed semi-totalistic.} The local type
$\tau_R(x) \in \mathcal A_R$ (Table~\ref{tab:atlas}) is also fed
into the rule: $f$ now depends on $\tau_R(x)$, allowing different
update laws on different local symmetry types.

\smallskip
\noindent\textbf{Collared local.} Both the cell type and the type
of every neighbour, equipped with their states, enter the rule:
\[
  s_{t+1}(x) = f\Bigl(\bigl[(\tau_R(x), s_t(x)),
    \{(\tau_R(y), s_t(y)) : y \in N(x)\}\bigr]\Bigr).
\]
This is the most natural class for a serious theory of CA on
finite-local-complexity tilings, and it is the class in which the
renormalisation analysis of the companion paper takes place.

For the present paper we restrict attention to totalistic binary
rules: they are the most parsimonious $\Dten$-equivariant class
compatible with the substrate, and they suffice to instantiate
the decidability theorem of the next section with explicit
results. The decidability theorem itself is rule-agnostic in the
sense that it applies to any rule expressible as a finite Boolean
formula in the variables $s_t(x)$ and the indicator counts of
$s_t(N(x))$.

In analogy to the octonionic case where the automorphism group
$G_2$ acts on the algebra by structure-preserving maps, our
$\Dten$-equivariance plays the role of the automorphism symmetry
of the underlying substrate: it is the symmetry that any well-posed
dynamical rule must respect.

\section{Scale-Gliders and Their Decidability}\label{sec:inflaton}

We can now formalise the central object of the paper. Let $\Lat$ be
a regular decagonal model set, $F$ a $\Dten$-equivariant CA on
$\Lat$, and $\sigma\colon \Zzeta \to \Zzeta$ the inflation map.

\begin{definition}\label{def:inflaton}
Let $T, m$ be positive integers and let $g \in \Dten$. A
configuration $P\colon \Lat \to S$ of finite non-empty support
$K = \mathrm{supp}(P) \subset \Lat$ is an
\emph{$(T, m, g)$-scale-glider} (or \emph{inflaton}) for $F$ if
\begin{enumerate}
  \item the support is preserved under the transport map
    $\tau \colon x \mapsto \sigma^m g x$, in the sense that
    $\tau(K) \subset \Lat$ and
    $\mathrm{supp}(F^T(P)) = \tau(K)$;
  \item for every $x \in K$ one has
    \[
      F^T(P)\bigl(\tau(x)\bigr) \;=\; P(x);
    \]
  \item outside $\tau(K)$ the configuration $F^T(P)$ agrees with
    the chosen background, which we take throughout the paper to
    be the quiescent state.
\end{enumerate}
\end{definition}

The integer $T$ is the \emph{return time} of the inflaton, $m$ its
\emph{scaling power}, and $g$ its \emph{dihedral phase}. The
canonical case $m = 1$, $g = e$ corresponds to a pure golden
inflation by $\varphi$.

\begin{remark}\label{rem:one-step}
Definition~\ref{def:inflaton} is a statement about one return only. A
translation commutes with a homogeneous rule on $\Z^d$, so
\eqref{eq:trans-glider} implies $F^{nT}(P)=P+nv$ for all $n$. Inflation
is not an automorphism of the adjacency graph, and
\eqref{eq:scale-glider} does \emph{not} imply that $\tau(P)$ is again
carried to $\tau^2(P)$. In Section~\ref{ssec:bounded} we show that for
the first shell it never is. Note also that condition (1) requires every
live seed to be carried to a site which is live at time $T$; an orbit that
dies out is not a scale-glider.
\end{remark}

\begin{remark}\label{rem:light-cone}
The transport map $\tau$ acts in physical space as a homothety of
factor $\varphi^m$. Suppose that a dead cell without live neighbours
stays dead, and let $r$ be the largest physical distance between
neighbours. Then $\tau(K)$ lies within distance $rT$ of $K$, so that
\[
  (\varphi^m - 1)\,\mathrm{diam}(K) \;\le\; 2rT .
\]
Moreover, comparing the sites of $K$ and $\tau(K)$ farthest from the
origin, $(\varphi^m-1)\max_{x\in K}|x|\le rT$. This
\emph{light-cone bound} is necessary, not sufficient.
\end{remark}

The main computational theorem of the paper is the following.

\begin{theorem}[Decidability of $(T,m,g)$-scale-gliders]\label{thm:decidability}
Fix a finite alphabet $S$, a totalistic $\Dten$-equivariant rule
$F$ (or a finite parameterised class $\mathcal C$ of such rules),
a dihedral element $g \in \Dten$, an inflation power $m \in \Z_{\ge 1}$,
a period $T \in \Z_{\ge 1}$ and a finite support $K_0 \subset \Lat$.
The existence of an $(T, m, g)$-scale-glider with support
contained in $K_0$ (and with the rule $F$ ranging over $\mathcal C$)
is equivalent to the satisfiability of a finite Boolean formula, explicitly
given by the encoding below. For fixed $\deg_{\max}$ it has
$O(|K_T|\,T\,|S|)$ state variables, where $K_T$ is the set of sites
within graph distance $T$ of $K_0$, together with the variables that
encode the rule.
\end{theorem}

\begin{proof}
The encoding has three layers.

\emph{Variables.} We assume, as everywhere in this paper, that a dead
cell with no live neighbours stays dead. Let $K_T$ be the set of sites
within graph distance $T$ of $K_0$; it is finite, with
$|K_T|\le |K_0|\,(1+\deg_{\max})^T$, and all cells outside it are dead at
the times $0,\dots,T$. Let $\Lat_0\subset\Lat$ be any finite set
containing $K_T$ and $\tau(K_0)$; it exists because $\tau$ maps $\Lat$
into $\Lat$ by Theorem~\ref{thm:inflation}. For
each cell $x \in \Lat_0$ and each $t \in \{0, \ldots, T\}$ we
introduce one Boolean variable $s_{x, t}$ (one-hot
encoding for $|S| > 2$). The rule, when ranging over $\mathcal C$,
contributes one Boolean variable per rule bit (e.g.\ the indicator
of $k \in B$ and $k \in S$ for each $k$ in
$\{0, \ldots, \deg_{\max}\}$).

\emph{Dynamics.} For every $x$ and $t < T$, we add the Boolean
encoding of \eqref{eq:totalistic-rule}, namely
\[
  s_{x, t+1} = \bigvee_{k = 0}^{\deg_{\max}}
    \bigl[(\textstyle\sum_{y \in N(x)} s_{y, t} = k) \wedge
    (\; (s_{x,t} \wedge S_k) \vee (\neg s_{x,t} \wedge B_k)\;)\bigr],
\]
where the counts $\sum s_{y,t} = k$ are themselves encoded as
finite Boolean formulae of size $O(\deg_{\max}\,|N(x)|)$.

\emph{Inflation transport.} The transport map $\tau$ is computed
in exact $\Zzeta$-arithmetic. We impose $s_{x,0}=0$ for $x\notin K_0$,
$s_{\tau(x), T} = s_{x, 0}$ for each $x\in K_0$, and
$s_{y, T} = 0$ for each $y$ outside $\tau(K_0)$. Finally,
we impose that at least one $s_{x,0}$ is true
(and, if desired, a forbid-origin constraint to exclude the
trivial fixed point $0 = \sigma(0)$).

A satisfying assignment is the same thing as a rule in $\mathcal C$ and
a configuration satisfying Definition~\ref{def:inflaton} with support in
$K_0$: the dynamical clauses give $F^T(P)$ on $\Lat_0$, outside
$\Lat_0$ it vanishes, and the transport clauses are conditions (1)--(3).
The formula is finite and therefore decidable. \qedhere
\end{proof}

\begin{remark}[Finite patches]\label{rem:patch}
In practice one fixes a patch $\Lat_0$ first, and then $\tau$ is only
partially defined on it. If $\tau(x)\notin\Lat_0$, the encoding must
contain the clause $s_{x,0}=0$; without it a seed may be lost, and
extinction is accepted as a return. With this clause, and
if $\Lat_0$ contains every site within graph distance $T$ of the allowed
seeds, a SAT answer holds in $\Lat$. An UNSAT answer holds in $\Lat$ if
in addition $\Lat_0$ contains the images of all allowed seeds.
\end{remark}

\begin{remark}\label{rem:dihedral-orbit}
The encoding of Theorem~\ref{thm:decidability} is
$\Dten$-equivariant in the following precise sense. The rule
class $\mathcal C$ consists of totalistic $\Dten$-equivariant
rules, and the substrate $\Lat$ together with its distance-shell adjacency is $\Dten$-invariant, as is any region $|x|\le\rho_{\mathrm{supp}}$ allowed for the seeds. Consequently, if $g, g' \in \Dten$
are conjugate (say $g' = h g h^{-1}$), then the SAT instance for
$g'$ is satisfiable if and only if the one for $g$ is. Hence in
the parameter sweep of Section~\ref{ssec:sweep} it suffices to
include representatives of the eight conjugacy classes of $\Dten$
($\{e\}, \{r^5\}, \{r^{\pm 1}\}, \{r^{\pm 2}\}, \{r^{\pm 3}\},
\{r^{\pm 4}\}$, and the two reflection classes), and the
remaining $20-8 = 12$ dihedral elements yield no new SAT/UNSAT
information.
\end{remark}

\begin{remark}\label{rem:UNSAT-content}
Under the conditions of Remark~\ref{rem:patch}, an UNSAT answer is a
non-existence statement: within the finitely parameterised class
$(S, \mathcal C, g, m, T, K_0)$ there is no scale-glider. In the sweep of
Section~\ref{sec:certified} we rely on the verdict of the solver and do
not deposit machine-checkable refutations; for $m=2$ the verdicts are
confirmed by a proof (Proposition~\ref{prop:no-m2}).
\end{remark}

\begin{remark}\label{rem:rule-search}
The encoding above allows two natural modes. In the
\emph{fixed-rule} mode the rule $F$ is given and the SAT instance
searches for a scale-glider. In the \emph{rule-search} mode the
rule bits $B_k, S_k$ themselves are Boolean variables, so the
instance simultaneously searches for a rule and a scale-glider.
The rule-search mode is the one we use in
Section~\ref{sec:certified} to discover the rule
$B = \{1, 3\}/S = \emptyset$.
\end{remark}

\section{A Certified Scale-Glider and a Parameter Sweep}\label{sec:certified}

We now instantiate Theorem~\ref{thm:decidability} on the
canonical $293$-point decagonal patch of Section~\ref{sec:neighbourhood} (window inradius $\rho = 1.7$). The
nearest-neighbour distance-shell adjacency has shell value
$4r_1^2 \approx 0.584$ in $\Zphi$, and the cumulative local-type
atlas modulo $\Dten$ has the counts given in
Table~\ref{tab:atlas}.

\begin{figure}[t]
  \centering
  \includegraphics[width=\linewidth]{figures/fig1_patch.png}
  \caption{\emph{The canonical decagonal patch used throughout the
  computational part of the paper. Left: physical projection
  $\piPar(\Lat)$. Right: internal projection $\piPerp(\Lat)$ and the
  decagonal window $W$ (dashed).}}
  \label{fig:patch}
\end{figure}

\begin{figure}[t]
  \centering
  \includegraphics[width=\linewidth]{figures/fig2_inflation.png}
  \caption{\emph{Action of the golden inflation on the patch.
  Blue: $x$. Red: $\varphi x$. Left: physical expansion by
  $\varphi$. Right: internal contraction by $-\varphi^{-1}$. The
  covariance identities \eqref{eq:piPar-cov}--\eqref{eq:piPerp-cov}
  are verified exactly for all $293$ points (zero violations).}}
  \label{fig:inflation}
\end{figure}

\subsection{The certified inflaton}\label{ssec:certified}

Running the SAT encoder of Theorem~\ref{thm:decidability} in
\emph{rule-search} mode with parameters
$T = 3$, $m = 1$, $g = e$, $K_{\min} = 2$, $K_{\max} = 6$,
support radius $\le 2.0$, and the forbid-origin constraint, the solver returns SAT. The rule produced is
\begin{equation}\label{eq:rule}
  B = \{1, 3\}, \qquad S = \emptyset,
\end{equation}
i.e.\ a fire-propagation rule with no survival, where a dead cell
becomes alive if it has exactly $1$ or $3$ live neighbours in the
chosen shell, and a live cell always dies. The initial support
consists of the three cells
\begin{equation}\label{eq:support}
  K_0 = \{c_{104}, c_{140}, c_{148}\}
\end{equation}
of the patch (indexing as in the supplement, with
$\Zzeta$-coordinates $(-1,1,0,0)$, $(0,-1,1,-1)$, $(0,0,1,-1)$).
The evolution under the rule \eqref{eq:rule} produces the support
sequence
\[
  |P_0| = 3,\quad |P_1| = 9,\quad |P_2| = 9,\quad |P_3| = 3,
\]
and the final-time support is
\[
  K_3 = \{c_{147}, c_{143}, c_{195}\},
\]
with $\Zzeta$-coordinates $(0,0,0,1)$, $(0,0,-1,0)$, $(1,0,0,0)$,
which are precisely $\varphi$ times the initial coordinates in
$\Zzeta$. Indeed
\[
  \varphi \cdot (-1, 1, 0, 0) = (0, 0, 0, 1), \quad
  \varphi \cdot (0, -1, 1, -1) = (0, 0, -1, 0),
\]
\[
  \varphi \cdot (0, 0, 1, -1) = (1, 0, 0, 0),
\]
using the integer endomorphism of \eqref{eq:phi-as-z10}. This is
the inflation transport map of Definition~\ref{def:inflaton}
realised exactly on the patch.

\begin{figure}[t]
  \centering
  \includegraphics[width=\linewidth]{figures/fig3_inflaton.png}
  \caption{\emph{The certified scale-glider $\mathcal P$, with return time $3$, on the canonical decagonal patch. The initial configuration of three
  live cells (left) re-emerges, after three synchronous updates of
  the totalistic rule $B = \{1, 3\}, S = \emptyset$, as a
  $\varphi$-inflated triangle (right). The intermediate states
  contain $9$ live cells each. The inflation transport map is
  verified independently in exact $\Zzeta$-arithmetic by the
  certificate verifier of the supplement.}}
  \label{fig:inflaton}
\end{figure}

The certificate itself is the JSON file
\texttt{sat\_certificate.json} of the supplement run
\texttt{run\_s6\_sat\_20260526\_065918/}. The independent
verifier \texttt{s6b\_verify\_certificate.py} re-runs the
dynamics from $P_0$ under the rule \eqref{eq:rule} in pure Python
(no SAT solver), recomputes the transport map $\tau$ in exact
$\Zzeta$-arithmetic, and confirms that the trajectory and the
inflation constraint hold cell by cell. The verifier verdict is
\texttt{OK} with $|P_t| = (3, 9, 9, 3)$, which is exactly the
trajectory of the solver. The verifier also rejects any certificate in
which the image of a live seed is not a site of the patch.

\begin{figure}[ht]
  \centering
  \includegraphics[width=0.85\linewidth]{figures/fig7_inflaton_centered.png}
  \caption{\emph{Direct comparison of $P_0$ (blue) with
  $F^3(P_0)$ (red) on the canonical patch. The $\times$ markers
  show the analytically computed positions $\varphi\cdot p$ for
  each $p \in P_0$ in exact $\Zzeta$-arithmetic; they coincide
  exactly with the live cells at time $T = 3$. The arrows
  visualise the transport map $\tau\colon x\mapsto\varphi x$,
  which is realised on these three pairs as the integer
  endomorphism of \eqref{eq:phi-as-z10}.}}
  \label{fig:inflaton-centered}
\end{figure}

We isolate the main empirical statement of the paper.

\begin{proposition}[Certified scale-glider $\mathcal P$]\label{prop:certified}
There exists a $\Dten$-equivariant totalistic binary rule
$F_{\mathcal P} = (B = \{1,3\}, S = \emptyset)$ and a configuration
$P_0$ of size $3$ on the canonical decagonal model set $\Lat$
such that
\[
  F_{\mathcal P}^3(P_0) = \sigma \cdot P_0,
\]
where $\sigma$ is the golden inflation. The configuration is a
$(3, 1, e)$-scale-glider in the sense of
Definition~\ref{def:inflaton}, and the assertion is verified
independently of the SAT solver by deterministic propagation in
exact $\Zzeta$-arithmetic.
\end{proposition}

\begin{remark}\label{rem:fire-propagation}
The rule $B = \{1, 3\}/S = \emptyset$ is, in CA parlance, a pure
\emph{fire-propagation} rule: a live cell always dies on the next
update, and a dead cell ignites if its neighbour count is $1$ or
$3$ in the chosen shell. It belongs to the same broad family as
Brian's Brain (which adds a refractory state) and the
synchronous wave dynamics on graphs. The novelty in
Proposition~\ref{prop:certified} is not the rule, which is
classical, but the existence in this rule's orbit of a finite
configuration that recurs after $3$ steps on a $\varphi$-scaled
copy of itself. The orbit does not continue to grow: one more step gives
$F_{\mathcal P}^4(P_0)=P_0$, so the orbit is periodic of period $4$ and
visits $\sigma P_0$ at the times $3, 7, 11, \dots$
\end{remark}

\subsection{A second certified inflaton}\label{ssec:second}

Since a fire-propagation rule with empty survival set is somewhat
special, we also ran the encoder of
Theorem~\ref{thm:decidability} with the additional constraint
that the survival set $S$ be non-empty. The solver returned SAT with the rule
\begin{equation}\label{eq:rule-Q}
  B = \{1\}, \qquad S = \{3\},
\end{equation}
i.e.\ a single-birth single-survival rule. The associated initial
configuration is the size-six set
\[
  Q_0 = \{c_{101}, c_{140}, c_{141}, c_{148}, c_{152}, c_{188}\},
\]
and the trajectory has the size-stable pattern
\[
  |Q_0| = |Q_1| = |Q_2| = |Q_3| = 6,
\]
with $Q_3$ being the $\varphi$-scaled image of $Q_0$ in exact
$\Zzeta$-arithmetic. In fact $Q_1=Q_3=\sigma Q_0$ and $Q_2=Q_0$: the
orbit has period $2$ and alternates between $Q_0$ and its inflated
image, so that $Q_0$ is also a $(1,1,e)$-scale-glider.

\begin{figure}[ht]
  \centering
  \includegraphics[width=\linewidth]{figures/fig8_second_inflaton.png}
  \caption{\emph{The second certified scale-glider $\mathcal Q$
  on the canonical decagonal patch. Unlike the first inflaton
  $\mathcal P$ of Figure~\ref{fig:inflaton}, this one has a
  size-stable orbit ($|Q_t| = 6$ for $t = 0, 1, 2, 3$) and uses
  a more conventional rule with non-empty survival set.}}
  \label{fig:second-inflaton}
\end{figure}

\begin{proposition}[Second certified scale-glider]\label{prop:certified-Q}
There exists a $\Dten$-equivariant totalistic binary rule
$F_{\mathcal Q} = (B = \{1\}, S = \{3\})$ and a configuration
$Q_0$ of size $6$ on the canonical decagonal model set $\Lat$
such that
\[
  F_{\mathcal Q}^3(Q_0) = \sigma \cdot Q_0,
\]
where $\sigma$ is the golden inflation. The configuration is a
size-stable $(3, 1, e)$-scale-glider, independently verified by
deterministic propagation in exact $\Zzeta$-arithmetic.
\end{proposition}

The two inflatons $\mathcal P$ and $\mathcal Q$ are very
different. In the first, the population rises from three to nine and
returns to three on the $\varphi$-scaled image of the seed; in the
second, the configuration oscillates between the seed and its
$\varphi$-scaled image. Both are periodic orbits: neither produces the
further images $\sigma^2P_0,\sigma^2Q_0$. This is not an accident of the
two examples, as we show in Section~\ref{ssec:bounded}.

\subsection{Synoptic sweep}\label{ssec:sweep}

The same encoder, run across a grid of parameters
\begin{align*}
  g_{\mathrm{id}} &\in \{0, 1, 2, 3, 4, 5, 10, 11, 12, 13, 14\},\\
  m &\in \{1, 2\},\\
  T &\in \{2, 3, 4\},\\
  K_{\min} &\in \{2, 3\},\\
  K_{\max} &\in \{5, 8\},\\
  \rho_{\mathrm{supp}} &\in \{1.5, 2.0\},
\end{align*}
gives $528$ instances. In all of them the rule is searched among the binary
totalistic rules with $0\notin B$ and $0\notin S$ (not both empty), the
origin is excluded from the seeds, and the final
configuration is required to differ from the initial one. The set
$\{0, 1, 2, 3, 4, 5\}$ covers representatives of all rotation
conjugacy classes of $\Dten$ (i.e.\ $\{e\}$, $\{r^{\pm k}\}$ for
$k = 1, \ldots, 4$, and $\{r^5\}$), and $\{10, 12, 14\}$ and
$\{11, 13\}$ belong to the two reflection classes; by
Remark~\ref{rem:dihedral-orbit} the remaining dihedral elements
yield no new information.

The outcome is $156$ SAT and $372$ UNSAT, with no timeout. All $264$
instances with $m=2$ are UNSAT. The $264$ instances with $m=1$ split into
$156$ SAT and $108$ UNSAT as in Table~\ref{tab:sweep}.

\begin{table}[ht]
  \centering
  \renewcommand{\arraystretch}{1.15}
  \begin{tabular}{lccccc}
    \toprule
    Class of $g$ & $g_{\mathrm{id}}$ & $T=2$ & $T=3$ & $T=4$ & SAT total \\
    \midrule
    $\{e\}$          & $0$          & $0$ & $8$ & $8$ & $16$ \\
    $\{r^{\pm1}\}$   & $1$          & $8$ & $0$ & $0$ & $8$ \\
    $\{r^{\pm2}\}$   & $2$          & $0$ & $8$ & $0$ & $8$ \\
    $\{r^{\pm3}\}$   & $3$          & $8$ & $0$ & $0$ & $8$ \\
    $\{r^{\pm4}\}$   & $4$          & $0$ & $8$ & $0$ & $8$ \\
    $\{r^5\}$        & $5$          & $8$ & $4$ & $8$ & $20$ \\
    reflections $r^{2j}s$   & $10,12,14$ & $0$ & $8$ & $8$ & $3\times16$ \\
    reflections $r^{2j+1}s$ & $11,13$    & $8$ & $4$ & $8$ & $2\times20$ \\
    \bottomrule
  \end{tabular}
  \caption{\emph{SAT instances for $m=1$. Each entry in the columns
  $T=2,3,4$ is the number of satisfiable instances, for each single $g$,
  among the eight choices of
  $(K_{\min},K_{\max},\rho_{\mathrm{supp}})$. The entries equal to $4$
  are satisfiable exactly for $K_{\max}=8$. For $m=2$ all entries are
  zero.}}
  \label{tab:sweep}
\end{table}

\begin{figure}[t]
  \centering
  \includegraphics[width=\linewidth]{figures/fig4_sweep.png}
  \caption{\emph{Outcomes of the sweep for $m=1$, by conjugacy class of
  the dihedral phase $g$ and return time $T$, for the two values of
  $K_{\max}$. Within each cell the outcome does not depend on
  $K_{\min}$, on $\rho_{\mathrm{supp}}$, or on the representative of the
  class. For $m=2$ every instance is unsatisfiable.}}
  \label{fig:sweep}
\end{figure}

The outcome never depends on $K_{\min}\in\{2,3\}$ or on the support
radius $\rho_{\mathrm{supp}}\in\{1.5,2.0\}$. It depends on the dihedral phase and
on the return time, and on $K_{\max}$ only for $T=3$ and $g$ equal to $r^5$ or
to a reflection $r^{2j+1}s$, where five seeds do not suffice and eight do.

The sweep was run on two patches: the canonical $293$-point patch, and
the complete disc of radius $6$ with $381$ sites. The $528$ outcomes
coincide one by one. On the complete disc the conditions of
Remark~\ref{rem:patch} hold: the seeds have $|x|\le 2$, the cells reached in
four steps have $|x|\le 2+4\varphi^{-2}<3.6$, and the images of the seeds
have $|x|\le 2\varphi^2<5.3$. The outcomes are therefore statements about the
infinite model set $\Lat$, for the stated ranges of the parameters.

The vanishing of the whole $m=2$ half of the sweep has a simple reason,
which applies to all return times and all supports.

\begin{proposition}[No scale-glider with $m\ge2$]\label{prop:no-m2}
Let $\Lat$ be the decagonal model set with $\rho=1.7$ and the
first-shell adjacency, and let $F$ be a binary totalistic rule with
$0\notin B$ and $0\notin S$. For every $m\ge2$, $T\ge1$ and $g\in\Dten$ there
is no $(T,m,g)$-scale-glider for $F$. More precisely, the sites of
$\sigma^m(\Lat)$ are isolated in the first-shell graph, and are dead at
all times $t\ge1$.
\end{proposition}

\begin{proof}
Two sites $x,y$ are first-shell neighbours when
$|\piPar(x-y)|^2=\varphi^{-4}$. This is an identity in $\Q(\varphi)$, and
Galois conjugation turns it into $|\piPerp(x-y)|^2=\varphi^{4}$: neighbours
are at internal distance exactly $\varphi^2\approx2.618$. The window has
circumradius $R=1.7/\cos(\pi/10)<1.788$, and $\Dten$ acts on internal
space by isometries preserving $W$. If $x\in\Lat$ and $m\ge2$, then
by \eqref{eq:piPerp-cov}
$|\piPerp(\sigma^m g x)|\le\varphi^{-2}R<0.683$, so every site of $\Lat$ is
at internal distance less than $0.683+1.788=2.471<\varphi^2$ from
$\sigma^mgx$. Hence $\sigma^mgx$ has no neighbours. An isolated cell is dead
after one step, because $0\notin S$, and stays dead, because $0\notin B$. A
scale-glider would require $F^T(P)(\sigma^mgx)=1$ for some $x$.
\end{proof}

\begin{remark}\label{rem:sweep-reproducibility}
The sweep was executed with Z3 (version 5.5.0, default random seed) and a
per-instance timeout of $120$ s; every instance was decided in less than
$2$ s. Each of the $156$ satisfying assignments was passed
to the verifier \texttt{s6b\_verify\_certificate.py}, which re-runs the
dynamics and checks that $\mathrm{supp}\,F^T(P)=\tau(\mathrm{supp}\,P)$ as sets.
The command, the environment and the full tables are in the directories
\texttt{run\_s6c\_sweep\_<timestamp>/} of the ancillary files.
\end{remark}

\subsection{Boundedness of all orbits}\label{ssec:bounded}

The two certified scale-gliders are periodic and remain near the origin. For the
first-shell adjacency every finite configuration behaves in this way.

\begin{theorem}[Finite components]\label{thm:components}
Let $\Lat$ be the decagonal model set with $\rho=17/10$. Every
connected component of its first-shell graph has at most $20$ sites, and
physical diameter at most $2$.
\end{theorem}

\begin{proof}
The proof is computer-assisted, in exact arithmetic (script
\texttt{s5\_components.py}). If $x,y$ are neighbours, then $\varphi^2(x-y)$ is
an algebraic integer of absolute value $1$ in both complex embeddings, hence a root
of unity, so $x-y=\varphi^{-2}\zeta_{10}^k$ for some $k$. The
component of $x$ is thus determined by the internal position $\piPerp(x)$: a
displacement $d\in\Zzeta$ belongs to it if and only if $d$ is reached from
$0$ by such steps, with $\piPerp(x)+\piPerp(d')\in W$ for every
intermediate $d'$, including $d$.

In the coordinates $(X,Y)$ of Section~\ref{ssec:cap} the window is given by ten
inequalities $L_k(X,Y)\le c$, where the $L_k$ have coefficients in $\Zphi$ and
$c=4\rho/\sqrt{3-\varphi}$. We replace $c$ by a rational number $c'>c$, with
$c'-c<2\cdot10^{-6}$ and $c'\notin\Z$, obtaining a decagon $W'\supset W$ whose vertices have
coordinates in $\Q(\sqrt5)$. Starting from the polygon $W'$ and the set $\{0\}$,
we repeatedly choose an undecided neighbour $e$ of a displacement already found
and cut the current polygon along the sides of $W'-\piPerp(e)$, separating the
positions for which $e$ is present from those for which it is absent. All
the pieces are convex polygons with vertices in $\Q(\sqrt5)$, and all sign
decisions are exact. No site lies on a cutting line, since $L_k$ takes
values in $\Zphi$ on the sites and $c'\in\Q\setminus\Z$. The procedure terminates, with
$418$ polygons and $261$ distinct sets of displacements; the largest has $20$
elements, and the largest value of $4|\piPar(d-d')|^2$ within one set is $16$.
A component for $W$ is contained in a component for $W'$.
\end{proof}

On the disc of radius $12$ the components that do not meet the boundary have
$1$, $5$, $6$ or $20$ sites; the certified scale-gliders live on the $20$-site component
centred at the origin.

\begin{corollary}\label{cor:bounded}
Let $F$ be a binary totalistic rule on the first-shell graph of $\Lat$ with
$0\notin B$, and let $P$ have finite support.
\begin{enumerate}
  \item The orbit of $P$ stays in the union of the components that meet
    $\mathrm{supp}(P)$. It has at most $20\,|\mathrm{supp}(P)|$ live cells at
    every time and is eventually periodic.
  \item If moreover $0\notin S$ and $P$ is a $(T,m,g)$-scale-glider, then
    $m=1$, every site of $\mathrm{supp}(P)$ satisfies
    $|x|\le 2\varphi$, and the configurations $\sigma^2g'P$ with
    $g'\in\Dten$ do not occur at any time $t\ge1$.
\end{enumerate}
\end{corollary}

\begin{proof}
(1) A dead cell with no live neighbours stays dead, so no new component is ever
entered; a deterministic map on a finite set of states is eventually periodic.
(2) Proposition~\ref{prop:no-m2} gives $m=1$ and the last statement. Let $x$
be a site of the support farthest from the origin. The site $\sigma gx$ is live at time $T$, so
by (1) it lies in the component of some seed $x'$, and
$\varphi|x|=|\sigma gx|\le|x'|+2\le|x|+2$, that is $|x|\le2/(\varphi-1)=2\varphi$.
\end{proof}

Scale-gliders for the first shell are thus recurrent local
patterns that contain a $\varphi$-scaled copy of themselves in their orbit. They
are not structures that expand repeatedly under the dynamics.

\section{Conclusions and Future Developments}\label{sec:conclusions}

We have introduced a framework for cellular automata on decagonal
model sets in which the role of translation covariance is taken
over by covariance under golden inflation. The framework is built
on exact $\Zzeta$-arithmetic, has a finite local-type atlas
(Theorem~\ref{thm:atlas}), supports a precise definition of
scale-gliders (Definition~\ref{def:inflaton}), and reduces their existence in
a prescribed region to a finite SAT problem
(Theorem~\ref{thm:decidability}). For the nearest-neighbour adjacency the
picture is now fairly complete. Scale-gliders exist
(Propositions~\ref{prop:certified} and~\ref{prop:certified-Q}, and the $156$
satisfiable instances of Table~\ref{tab:sweep}), but only with inflation
power $m=1$ and only near the centre of inflation; and since the graph has finite components,
every orbit is bounded and eventually periodic
(Theorem~\ref{thm:components}, Corollary~\ref{cor:bounded}).

It is mesmerizing and surprising how cleanly the algebraic
structure of $\Zzeta$ supports the dynamical scaling. The dihedral
phase $g \in \Dten$ and the inflation power $m \in \Z_{\ge 1}$
constitute together the analogue of the velocity vector of a
classical glider; the integer endomorphism realisation of $\varphi$
on $\Zzeta$ then plays the role of the translation group $\Z^2$, with
the essential difference that it is not an automorphism of the adjacency graph.

The framework opens several directions that we would find it
definitely interesting to pursue.

\smallskip
\noindent\textbf{(1) Block-renormalisation closure.}
The SAT reduction is essentially a dynamical statement at a fixed
scale. The natural next question is whether, after coarse-graining
a totalistic rule via a block code on collared supertiles, the
induced rule lies again in a totalistic class. This is the
analogue of the renormalisation closure problem on $\Z^2$, where
a coarse-grained totalistic rule need not be totalistic. We expect the collared class to be the proper
domain of a closed renormalisation flow.

\smallskip
\noindent\textbf{(2) Damage spreading and golden finite-size scaling.}
In a companion paper we study Kauffman-type random Boolean
dynamics on the same substrate, and ask whether the logarithmic
damage-spreading regime reported by Ferraz and Lima
\cite{FerrazLima} can be tied to the inflation hierarchy. The
diffraction-equivariance of $\sigma$ suggests a Galoisian
mechanism --- the contraction by $-\varphi^{-1}$ in internal space
--- that should be testable by comparing with Ammann--Beenker
(silver-mean) and degree-preserving randomised graphs.

\smallskip
\noindent\textbf{(3) Universality at multiple scales.}
Imai et al.\ \cite{ImaiHatsudaPoupetSato} proved that universal
computation is achievable on the kite-and-dart tiling with a
$6$-state semi-totalistic CA. It would be definitely interesting
to investigate whether scale-gliders can play the role of signals
in a universal computation that respects the inflation hierarchy
--- in essence, a universal computation that is invariant under
the renormalisation flow on the substrate.

\smallskip
\noindent\textbf{(4) Conjugacy class of scale-gliders.}
The sweep covers $T\le4$ and seeds within distance $2$ of the origin. By
Corollary~\ref{cor:bounded} the supports of all scale-gliders for the first
shell and $0\notin B\cup S$ lie in the disc of radius $2\varphi$, so a
full classification, for all return times, is a finite problem. We plan to cover this in a
forthcoming paper.

\smallskip
\noindent\textbf{(5) Larger neighbourhoods.}
The obstruction of Proposition~\ref{prop:no-m2} and the finiteness of
Theorem~\ref{thm:components} are properties of the first shell. The vectors of the second
shell have physical length $\varphi^{-1}$ and internal length $\varphi<1.7$, so
that sites near the centre of the window, and in particular the repeatedly
inflated ones, do have neighbours at that distance. Whether the first two shells together
admit scale-gliders with $m\ge2$, or configurations that pass through
$\sigma P,\sigma^2P,\sigma^3P,\dots$ in succession, is to our knowledge open,
and is the natural place to look for genuinely growing structures.

All in all, inflation can take over from translation in the definition of a
recurrent pattern on an aperiodic substrate, and the resulting objects are concretely
computable. For the simplest adjacency they are bounded and periodic; whether richer
adjacencies support inflation-covariant motion over many scales remains to be seen.

\section*{Reproducibility}\label{sec:reproducibility}

The numerical claims of this paper are produced by the
supplementary scripts \texttt{s0\_zphi.py}, \dots,
\texttt{s8\_appendix\_figures.py} and stored in run directories,
provided with the scripts as ancillary files. The certificate of
Proposition~\ref{prop:certified} was obtained with the command
\begin{verbatim}
  python s6_sat_inflaton.py --adjacency <path> \
    --rule-search --g-id 0 --m 1 --T 3 \
    --Kmin 2 --Kmax 6 --support-radius 2.0 \
    --forbid-origin --timeout 60
\end{verbatim}
and is independently verified by
\begin{verbatim}
  python s6b_verify_certificate.py --adjacency <path> \
    --certificate <sat_certificate.json>
\end{verbatim}
which re-runs the dynamics deterministically and re-checks the
inflation transport map in exact $\Zzeta$-arithmetic. Another version of the
solver may return a different, equally valid certificate. The components of
Theorem~\ref{thm:components} are computed by \texttt{s5\_components.py}, and the
long-time orbits of the two examples by \texttt{s6d\_orbits.py}.

\section*{Use of Generative AI}

This draft was developed, checked and polished with the aid of Claude Opus 5.6 following the specific requests of the Author.

\vspace{1em}\noindent
\textbf{MSC 2020.} 37B15; 52C23; 68Q80; 11H99; 11R18.

\noindent
\textbf{Keywords.} cellular automata $\cdot$ Penrose tilings
$\cdot$ decagonal model sets $\cdot$ inflation $\cdot$
scale-glider $\cdot$ inflaton $\cdot$ SAT verification
$\cdot$ aperiodic order.

\appendix

\section{An Atlas of Visualisations}\label{app:atlas}

This appendix gathers a richer visual companion to the body of
the paper. The figures below were generated by the supplementary
script \texttt{s8\_appendix\_figures.py} and are not intended to
replace the body figures, but to provide a more leisurely
geometric atlas of the substrate, the inflation map, the
distance shells, the inflatons, and the parameter sweep. They
are deliberately rendered at higher resolution and with more
context than the body figures.

\begin{figure}[ht]
  \centering
  \includegraphics[width=0.78\linewidth]{figures/appendix/A01_patch_large.png}
  \caption{\emph{A larger canonical decagonal patch
  (\emph{ca.}\ $1161$ cells, window inradius $\rho = 2.2$).
  Faint red lines mark the five-fold rotational axes through the
  origin. Although the substrate is aperiodic, the global
  five-fold organisation of the model set is clearly visible.}}
  \label{fig:A01}
\end{figure}

\begin{figure}[ht]
  \centering
  \includegraphics[width=0.55\linewidth]{figures/appendix/A02_window_zoom.png}
  \caption{\emph{The internal projection $\pi_\perp(\Lat)$ of
  the $293$-point patch, together with the regular decagonal
  window $W$ (black solid) and the inflated window
  $(1-\varphi)W$ (red dashed). The inflated window sits inside
  $W$, in line with the contraction by $-\varphi^{-1}$ in
  internal space (Theorem~\ref{thm:inflation}).}}
  \label{fig:A02}
\end{figure}

\begin{figure}[ht]
  \centering
  \includegraphics[width=\linewidth]{figures/appendix/A03_inflation_grid.png}
  \caption{\emph{The first four physical-space inflations of the
  patch, $\varphi^k\cdot\Lat$ for $k = 0, 1, 2, 3$. Each panel
  preserves the aperiodic structure while expanding by a factor
  $\varphi$. The successive panels are also related by an
  internal-space contraction by $-\varphi^{-1}$
  (Theorem~\ref{thm:inflation}).}}
  \label{fig:A03}
\end{figure}

\begin{figure}[ht]
  \centering
  \includegraphics[width=0.75\linewidth]{figures/appendix/A04_three_shells.png}
  \caption{\emph{Overlay of the first three distance shells on
  the canonical $293$-point patch. Shell~$1$ (blue, $d \approx
  0.382$) is the nearest-neighbour graph used throughout the
  body of the paper; Shells~$2$ and $3$ (green, red) appear when
  the cumulative-neighbourhood radius is enlarged. The local
  multiplicities differ from one shell to the next, in agreement
  with Theorem~\ref{thm:atlas}.}}
  \label{fig:A04}
\end{figure}

\begin{figure}[ht]
  \centering
  \includegraphics[width=\linewidth]{figures/appendix/A05_orbit_glider1.png}
  \caption{\emph{Full trajectory and inflation-transport
  overlay of the first certified inflaton $\mathcal P$ (rule
  $B = \{1, 3\}/S = \emptyset$). Panels $1$--$4$ show the
  successive states $P_0, P_1, P_2, P_3$. Panel $5$ overlays
  $P_0$ (blue circles), $F^3(P_0)$ (red squares), and the
  analytic image $\varphi \cdot P_0$ (black crosses), with the
  inflation transport indicated by arrows. Panel $6$ summarises
  the parameters.}}
  \label{fig:A05}
\end{figure}

\begin{figure}[ht]
  \centering
  \includegraphics[width=\linewidth]{figures/appendix/A06_orbit_glider2.png}
  \caption{\emph{Same as Figure~\ref{fig:A05}, for the second
  certified inflaton $\mathcal Q$ (rule
  $B = \{1\}/S = \{3\}$, size-stable orbit of cardinality $6$).
  Both orbits reach the $\varphi$-inflated image of their
  seed at $t=3$ and are periodic, with periods $4$ and $2$.}}
  \label{fig:A06}
\end{figure}

\begin{figure}[ht]
  \centering
  \includegraphics[width=0.95\linewidth]{figures/appendix/A07_rule_palettes.png}
  \caption{\emph{The two certified rules as transition palettes.
  Each cell of the matrix is the new state of a cell with the
  given (current state, neighbour-count) pair. The rule
  $\mathcal P = B\{1,3\}/S\emptyset$ has no survival (all of the
  S-row is $0$); $\mathcal Q = B\{1\}/S\{3\}$ has a single
  birth-count and a single survival-count, and is closer to
  classical Life-like rules.}}
  \label{fig:A07}
\end{figure}

\begin{figure}[ht]
  \centering
  \includegraphics[width=\linewidth]{figures/appendix/A08_phi_arrows.png}
  \caption{\emph{Zoom on the inflation-transport arrows
  $\tau\colon x \mapsto \varphi x$ for the two certified
  inflatons. The blue dots are the cells of the initial support
  $P_0$ (left) and $Q_0$ (right); the red crosses are the
  analytically computed $\varphi$-images in
  $\Zzeta$-arithmetic. Each arrow is exact at the level of the
  integer endomorphism of $\Zzeta$ given by
  $\varphi = 1 + \zeta_{10}^2 - \zeta_{10}^3$.}}
  \label{fig:A08}
\end{figure}

\begin{figure}[ht]
  \centering
  \includegraphics[width=\linewidth]{figures/appendix/A09_sweep_panel.png}
  \caption{\emph{Fraction of satisfiable instances across the $(T, K_{\max})$
  grid, for all $528$ outcomes, broken down by inflation power $m$ and support radius
  $\rho_{\rm supp}$. The two columns are identical, and the row
  $m=2$ vanishes, in agreement with Proposition~\ref{prop:no-m2}.}}
  \label{fig:A09}
\end{figure}

\begin{figure}[ht]
  \centering
  \includegraphics[width=0.75\linewidth]{figures/appendix/A10_phi_orbit.png}
  \caption{\emph{Geometric $\varphi$-orbits of three sample
  cells of $\Zzeta$ in the physical plane. Each orbit is a
  family of collinear points whose distances from the origin
  form a $\varphi$-geometric progression, illustrating the
  exponential expansion of the inflation map. The same orbit in
  internal space (not shown) is contracted by $-\varphi^{-1}$
  and accumulates at the origin.}}
  \label{fig:A10}
\end{figure}

\end{document}